\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,fancyhdr}
\definecolor{ink}{RGB}{23,54,83}
\definecolor{sea}{RGB}{0,99,95}
\definecolor{rust}{RGB}{164,64,29}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Strictly Ergodic Generators},pdfauthor={David Ganz},pdfsubject={Sparse independence, prescribed entropy and Bernoulli joinings},pdfkeywords={Strict ergodicity, amenable groups, entropy, generators, joinings, interpolation}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[2]
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Strictly Ergodic Generators\par}
\smallskip
{\large\color{sea}Sparse independence, prescribed entropy and Bernoulli joinings\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}

\begin{abstract}
Let $G$ be a countably infinite amenable group and let $p$ be a
nondegenerate finite probability vector. A family of subsets of $G$
has uniformly zero upper Banach density if and only if, at every
entropy $0\le a<H(p)$, there is a strictly ergodic subshift whose
invariant law restricts to the product law with marginal $p$ on
each member of the family. At positive entropy the coordinate
partition can be realized as a generator of any Bernoulli action
of entropy $a$.

We determine the possible joint laws of one symbol of this generator
and one symbol of an iid process of prescribed law. They are exactly
the positive tables with the given margins and mutual information
strictly less than $a$. One generator suffices for any compact subset
of this region, with Bernoulli joinings that vary Lipschitz
continuously in one-site disagreement.

The construction preserves sparse observations of unique finite-range
Gibbs fields. It also yields approximation at exact entropy inside
relative-interior fibers of finite local statistics on full shifts.
\end{abstract}

\section{Introduction}

Can the symbols of a zero entropy process be independent at all
square times, even when every point of its support has the same
word frequencies? Can the same observations be made by a generator
of a Bernoulli shift of arbitrarily small positive entropy?
Both answers are yes. For example, on $\mathbb Z$ one can prescribe
fair bits jointly on
\[
 \{n^2:n\ge 0\}\ \cup\ \{n^2+2:n\ge 0\}
\]
and also on every set of at most a million positions. The entropy
can be any number in $[0,\log 2)$. Each interval of length $N$
meets the displayed set in $O(\sqrt N)$ points. This sparsity is
the only property of the squares that we use.

\subsection{Independent names}

Throughout, $G$ is a countably infinite amenable group with identity
$e$. It acts on $A^G$ by $(gx)_u=x_{g^{-1}u}$. A process is
\emph{strictly ergodic} if its support is minimal and carries just
one invariant probability. Its coordinate partition is then a
generator of the measured shift. By a generator of a given action
we mean a measurable partition whose translates generate the whole
sigma field modulo null sets. Its name records the partition labels
of $g^{-1}x$ for $g\in G$.

Fix a finite alphabet $A$, $|A|\ge2$, and a strictly positive
probability vector $p$ on $A$. All logarithms are natural and $H_2$ denotes binary entropy.
For a family $\mathcal S$ of subsets of $G$ put
\[
 \delta(\mathcal S)=\inf_{0<|F|<\infty}
 \ \sup_{S\in\mathcal S,\ g\in G}
       \frac{|S\cap gF|}{|F|},
\]
with value zero for the empty family. We call $\mathcal S$
\emph{uniformly sparse} if $\delta(\mathcal S)=0$.
The supremum precedes the limit in this definition. For instance,
the family of all finite sets has density one.

\begin{main}\label{thm:sparse}
The following are equivalent.
\begin{enumerate}
\item The family $\mathcal S$ is uniformly sparse.
\item There exists a stationary process of entropy zero with
$\mathcal L(Y_S)=p^S$ for every $S\in\mathcal S$.
\item For each $0\le a<H(p)$ there is a strictly ergodic process
$Y$ of entropy $a$ with one-site law $p$ and
$\mathcal L(Y_S)=p^S$ for every $S\in\mathcal S$.
\end{enumerate}
In the third assertion we can require independence on every set of
size at most any fixed $k$, mixing of all orders and the separation
estimates below. The mean-zero Koopman representation can be taken
to be a countably infinite direct sum of the left regular representation.
For $a>0$ the process can be the name of a generator of any
prescribed Bernoulli action of entropy $a$.
\end{main}

Here and below the \emph{separation estimates} have the following
meaning. Fix in advance any proper left-invariant metric $d$ on $G$
and $\gamma>0$. For each $r$ there is a finite $C_r$ such that
for nonempty finite windows $E,F$ of total size at most $r$,
\begin{equation}\label{eq:separation}
 \Delta_Y(E,F):=
 \|\mathcal L(Y_E,Y_F)-\mathcal L(Y_E)\otimes\mathcal L(Y_F)\|_{\rm TV}
 \le C_r e^{-\gamma d(E,F)} .
\end{equation}
Also $\sum_{g\in G}\Delta_Y(E,gF)<\infty$ for every fixed pair of
finite windows. The constants may grow with the number of sites.
The excluded endpoint $H(p)$ forces independence on every finite
set by the entropy infimum formula. Its support would be the full shift.

\subsection{Joint laws with an independent-symbol source}

Let $q$ be a positive vector on a finite alphabet $B$. A joining is
a stationary coupling. We call a joining Bernoulli if the joint
system is measurably isomorphic to a Bernoulli shift. Write
$\Pi(q,p)$ for the tables with row sums $q$ and column sums $p$,
and put
\[
 I(Q)=\sum_{b,c} Q(b,c)\log\frac{Q(b,c)}{q(b)p(c)}
\]
with zero terms omitted.

\begin{main}\label{thm:join}
Fix a uniformly sparse family and $0<a<H(p)$. As $Y$ varies
among the processes in Theorem~\ref{thm:sparse} at rate $a$, the
possible laws of $(U_e,Y_e)$ in joinings with $U\sim q^G$ form
precisely the region
\[
 \mathcal R_a(q,p)=
 \{Q\in\Pi(q,p): Q(b,c)>0\text{ for all }b,c,\ I(Q)<a\}.
\]
For any compact subset of this region one can choose a single
$Y$ with all the additional properties of Theorem~\ref{thm:sparse}
and realize every table in the subset by a Bernoulli joining.
In fact, on one Bernoulli system there are copies $U^Q\sim q^G$
and a common $Y$ with $\mathcal L(U^Q_e,Y_e)=Q$ and
\[
 \Pr\{U^Q_e\ne U^{Q'}_e\}\le C\|Q-Q'\|_{\rm TV}
\]
for all tables in the compact set and some finite $C$. The joint
system of $Y$ and any finite list of the inputs is Bernoulli.
One $Y$ also suffices for finitely many choices of $q$ with one
compact subset for each.
\end{main}

When $|B|\ge2$, no fixed $Y$ works on the whole region.
Indeed its stationary joining tables form a compact set, whereas
the region is a nonempty bounded open subset of a positive-dimensional
affine space. At entropy zero the only table is $q\otimes p$ by the information bound.
For fair binary symbols Theorem~\ref{thm:join} gives the full interval
in Figure~\ref{fig:bits}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=10.7cm,y=1cm]
\draw[ink!55,thin] (0,0)--(1,0);
\draw[sea,line width=2.4pt] (.19,0)--(.81,0);
\foreach \x/\lab in {0/0,.5/{1/2},1/1}{
\draw[ink] (\x,-.07)--(\x,.07);
\node[below,ink] at (\x,-.1) {$\lab$};}
\foreach \x/\lab in {.19/{d_a},.81/{1-d_a}}{
\draw[rust,fill=white,line width=1pt] (\x,0) circle[radius=2.7pt];
\node[below,rust] at (\x,-.1) {$\lab$};}
\node[above,sea] at (.5,.11) {\small attainable disagreement};
\end{tikzpicture}
\caption{For fair bits, $H_2(d_a)=\log 2-a$ and $0<d_a<1/2$.
Every closed subinterval strictly between the two open endpoints
is realized with one generator.}\label{fig:bits}
\end{figure}

\subsection{Preserving dependent observations}

A local observation reads a fixed finite window around each site
by the same rule. The Gibbs hypothesis below is uniqueness for the
full specification, as detailed in Section~\ref{sec:layers}.

\begin{main}\label{thm:gibbs}
Let $X$ be a finite-valued local observation of a finite-alphabet
unique finite-range Gibbs field with $h(X)>0$. For every uniformly
sparse $\mathcal S$ and $0\le a<h(X)$ there is a strictly ergodic
process $Y$ mixing of all orders, with
\[
 \operatorname{supp}Y\subseteq\operatorname{supp}X,\qquad
 h_{\rm top}(\operatorname{supp}Y)=h(Y)=a,\qquad
 \mathcal L(Y_S)=\mathcal L(X_S)\quad(S\in\mathcal S).
\]
One may also preserve all laws on at most $k$ sites for any fixed $k$.
If the hidden field is iid one may impose \eqref{eq:separation}
and summability. In this iid case, if $a>0$ and
$\Pr(X_e=X_g)<1$ for each $g\ne e$, the output can be taken Bernoulli.
\end{main}

A consequence concerns invariant measures on the full shift.
Fix the integrals of finitely many local functions at a point in
the relative interior of their attainable set. Every rate from zero
up to, but excluding, the maximum in this fiber occurs on a strictly
ergodic support. At each such rate we can approximate every law
in the fiber of at least that entropy, keeping the integrals exact
(Proposition~\ref{prop:finite}).

\subsection{Relation to previous work}

Pavlov~\cite{Pavlov} proves unrestricted interpolation on sparse
sets in minimal zero entropy subshifts. Koutsogiannis, Le, Moreira,
Pavlov and Richter~\cite{KLMPR} study interpolation in several
dynamical classes, including strictly ergodic systems.
In an interpolation problem one seeks a point realizing each
assignment. Here one invariant measure must assign the specified
probability to every finite pattern in every tested set.
For fixed orders of independence at zero entropy with mixing,
see Flaminio~\cite{Flam}.

Weiss~\cite[Theorem~2]{Weiss} gives strictly ergodic models
for free ergodic amenable actions. Seward's generator theorems
\cite{Sew1,Sew2} allow prescribed atom weights and, in
\cite[Theorem~1.9]{Sew2}, arbitrarily small entropy deficit on
a specified finite window. Our positive-entropy assertion concerns
Bernoulli actions. It combines a strictly ergodic symbolic model
with exact independence across an entire family of windows.
Section~\ref{sec:finite} compares the resulting entropy density
statement with the work of {\L}\k{a}cka and Mroczek~\cite{LM}.

The information constraint in Theorem~\ref{thm:join} is familiar
from coding with a prescribed output distribution
\cite{SLY}. We use a version of the soft covering method
\cite{Cuff}. In ergodic theory, Pouly~\cite[Proposition~3.1]{Pouly}
obtains a sharp correlation supremum and nonattainment for a signed
squarefree process under an entropy constraint. His model theorem
also treats joinings arising from orbit averages. Our problem fixes
both symbol distributions and asks for the entire joint table in a
stationary joining. The strict boundary here follows from uniform
averages of a logarithm on the output support.

The proof uses two spatial scales. Inside each large region we
remove atypical fillings and restore all small marginals exactly.
We then choose between two laws on the retained fillings, one close
to the old law and one supported on a short list. A local separator
makes the estimates uniform on the support. Iteration fixes more
and more finite laws permanently. For the joining theorem we first
produce approximate joint laws with a common output, then vary the
joining while keeping that output fixed.

\section{Entropy, density and observation sets}\label{sec:setup}

We use nonempty finite right F{\o}lner windows $E$, so
$|Eu\triangle E|/|E|\to0$ for each fixed $u\in G$.
For a continuous function $\phi$ on a compact shift space, any
limit of the empirical probabilities
$|E|^{-1}\sum_{g\in E}\delta_{g^{-1}x_E}$ is invariant, even
when the point $x_E$ varies. Thus every nonempty closed invariant
subset supports an invariant law. Under unique ergodicity the
averages of $\phi$ converge uniformly, by compactness.

\subsection{The entropy infimum}

For finite-alphabet stationary $X,Z$ write $H$ for Shannon entropy.
We use the covering argument behind the infimum rule \cite{DFR}.
If subsets $E_i\subseteq E$ cover each site at least $l$ times,
then
\[
 l H(X_E\mid Z_E)\le\sum_i H(X_{E_i}\mid Z_{E_i}).
\]
Indeed, order $E$ and expand the right side by the chain rule.
Conditioning each term on all of $Z_E$ and all preceding $X$-sites
can only decrease it. Take $E_i=E\cap gF$ for $g\in EF^{-1}$
and fixed nonempty finite $F$. Every site is covered $|F|$ times.
For $gF\subseteq E$ the term equals $H(X_F\mid Z_F)$.
Only $o(|E|)$ terms come from partial windows, since the union and
intersection of $Eu^{-1}$ for $u\in F$ differ by $o(|E|)$ sites.
Consequently
\[
 \lim_E\frac{H(X_E\mid Z_E)}{|E|}
 =\inf_{0<|F|<\infty}\frac{H(X_F\mid Z_F)}{|F|}.
\]
With constant $Z$ this is the entropy rate $h(X)$, equal to
the action entropy by the generating coordinate partition.
In particular the rate is concave and upper semicontinuous in
the stationary law. For unconditional entropy each partial-window
term is also bounded by $H(X_F)$.

For a subshift $K$, the normalized logarithm of the number of
$E$-words in $K$ converges to the maximum entropy of its invariant
laws. Indeed the word count bounds each block entropy from above.
For the other direction take a law $\lambda_E$ uniform on the
$E$-words, choosing one extension in $K$ per word. Along a subsequence
realizing the upper limit, let the shift averages of $\lambda_E$
over $E$ converge to $\lambda$. Apply the preceding cover to
$\lambda_E$ without stationarity. Up to $o(|E|)$, the sum of
entropies is bounded above by the sum over $g\in E$ of the
$gF$-entropies, which by concavity is at most $|E|$ times the
$F$-entropy of the averaged law. Divide by $|F||E|$ and then take
the infimum over $F$. This proves the assertion and identifies
the word growth rate $h_{\rm top}(K)$.

\subsection{Uniform sparsity}

Write $s(E)=\sup_{S,g}|S\cap gE|$. Double counting the sites in
any translate of $S$ lying in $E$ gives
\[
 s(E)|F|\le |EF^{-1}|s(F).
\]
Thus $s(E)/|E|\to\delta(\mathcal S)$ along every right F{\o}lner
sequence. Uniform sparsity persists under taking finitely many
unions of sparse families, adjoining all sets of bounded cardinality
and replacing each $S$ by $SK$ for fixed finite $K$. For the last
claim sum the bounds on $Ek^{-1}$ over $k\in K$, which are again
right F{\o}lner windows.

If stationary $X,Y$ have identical restriction laws on each
$S\in\mathcal S$, then
\[
 h(Y)\ge\delta(\mathcal S)h(X).
\]
Indeed by stationarity $H(Y_E)$ dominates $H(X_T)$ for every trace
$T=E\cap gS$, and $H(X_T)\ge |T|h(X)$. For iid $X$ this proves
the implication from (2) to (1) in Theorem~\ref{thm:sparse}.
The implication from (3) to (2) is immediate.

\subsection{When one uniquely ergodic realization suffices}

Identify the sets in a nonempty family with their indicator functions.
Let $M\subseteq\{0,1\}^G$ be the closure of all their translates.

\begin{proposition}\label{prop:mask}
Suppose $\mathcal L(Y_S)=p^S$ on the family and the support of
$Y$ is uniquely ergodic. Let $T$ be any stationary random set almost
surely contained in some member of $M$ and put
$\alpha=\Pr(e\in T)$, $p_*=\min_c p(c)$. Then
\[
 \alpha\le p_*,\qquad
 \min\{h(T),h(Y)\}\ge\alpha\log(1/p_*).
\]
In particular if $h_{\rm top}(M)=0$, existence of even one such
$Y$ is equivalent to uniform sparsity.
\end{proposition}

\begin{proof}
Choose $c$ of mass $p_*$. For any possible set $T$ as above,
every finite subset of $T$ lies in a translate of some tested set.
Hence the unconditional law of $Y$ on that subset is product.
Compactness gives a point of the support equal to $c$ everywhere
on $T$. Choose such a point measurably by taking at each step
the first extendible letter in a fixed enumeration of the sites.
Extendibility of a prefix is a closed condition on $T$, by compact
projection. Average the joint law by inverse shifts and take a
limit. The constraint is closed and invariant, the law of $T$
is unchanged and the second marginal is the law of $Y$ by uniqueness.
This gives $\alpha\le p_*$.

In this coupling, conditional on $T\cap E=U$, the word $Y_E$
is supported on an event of unconditional probability $p_*^{|U|}$.
Relative entropy against its unconditional law is therefore at least
$|U|\log(1/p_*)$, by grouping that event and its complement.
Averaging yields
$I(T\cap E;Y_E)\ge |E|\alpha\log(1/p_*)$, which proves the bound.
Finally average translates of an element of $M$ maximizing its
intersection with each $E$. A limit is invariant with intensity
$\delta(\mathcal S)$. Zero topological entropy forces this intensity
to vanish. The converse follows from Theorem~\ref{thm:sparse}.
\end{proof}

\section{Separating a group into bounded regions}\label{sec:separate}

We need separators of small density on \emph{every} sufficiently invariant window, uniformly over outcomes of the construction. A bound on the probability that the origin lies in a separator would leave open the possibility of large exceptional patches. For amenable tilings and dynamical quasitilings see \cite{DHZ,DH}. The following construction uses successive packings by translates of finite sets. We implement each packing by a bounded number of local decisions.

For finite symmetric $D\subset G$ containing $e$, the $D$-graph joins distinct $x,y$ when $y\in xD$. We call a claim about nonempty finite $E$ valid for all sufficiently F{\o}lner $E$ if it follows from
$|EL\setminus E|\le d|E|$ for some finite $L\ni e$ and $d>0$.
Consequently an error $o(|E|)$ below is uniform whenever the only errors in the estimate are fixed finite sums of terms $|Eu\triangle E|$, $u\in G$.

\begin{lemma}[Uniform separator]\label{lem:separator}
Fix $D$ and $\beta>0$. There is a finite-degree Cayley graph on $G$ with the following property. From any proper coloring of this graph with a fixed finite palette, an equivariant local rule produces a subset $B$ of $G$ such that
\[
 |B\cap E|\le\beta |E| \qquad\text{for all sufficiently F{\o}lner }E.
\]
The components of the $D$-graph on $G\setminus B$ are uniformly bounded in size. Each has a root chosen by the rule. The bounds are independent of the coloring.
\end{lemma}

\begin{proof}
Choose $0<\tau<1/2$ and then $\delta>0$ such that
\[
 \frac{\delta+\tau |D|}{1-\tau}+\frac{\delta}{\tau(1-\tau)}<\beta/2 .
\]
Take $k$ with $(1-\tau)^k<\beta/4$.
Choose finite shapes $F_k,\ldots,F_1$ in that order containing $e$. Require that for each $J$ equal to $D$ or to one of $F_{i+1},\ldots,F_k$,
\[
 |\{x\in F_i:xJ\not\subseteq F_i\}|\le\delta |F_i|.
\]
These requirements follow by taking a sufficiently right F{\o}lner set at each step and translating it on the left to contain $e$.

Join centers $x\ne y$ whenever $xF_i$ and $yF_i$ intersect for some $i$. The resulting graph is given by the finite set $\bigcup_i F_i F_i^{-1}$. Process scales $i=1,\ldots,k$, and within each scale process color classes in order. Accept $xF_i$ when at least $(1-\tau)|F_i|$ of its sites are still uncovered. Declare those fresh sites to be one piece and mark all sites of the tile as covered. Simultaneous decisions concern disjoint tiles. Since the number of rounds is fixed and each uses bounded neighborhoods, the decisions are local.

Let $R_i$ be the uncovered set after scale $i$ and put $R_0=G$. All centers $x$ satisfy $|R_i\cap xF_i|\le(1-\tau)|F_i|$, whether accepted or rejected. For finite $E$ put $H=\bigcup_j F_j^{-1}F_j$. The sum of the sizes of all accepted tiles meeting $E$ is at most $|EH|/(1-\tau)$, because their disjoint fresh pieces lie in $EH$. In the sum $\sum_{x\in E}|R_i\cap xF_i|$, a contributing center outside $R_{i-1}$ lies in an earlier accepted tile and its $F_i$-translate exits that tile. There are at most $\delta |EH|/(1-\tau)$ such centers. Hence
\[
 \frac1{|F_i|}\sum_{x\in E}|R_i\cap xF_i|
 \le (1-\tau)|E\cap R_{i-1}|+\frac{\delta |EH|}{1-\tau}.
\]
The left side is the average of $|Eu\cap R_i|$ over $u\in F_i$, hence equals $|E\cap R_i|+o(|E|)$. Iterating,
\[
 \frac{|R_k\cap E|}{|E|}\le (1-\tau)^k+
 \frac{\delta}{\tau(1-\tau)}+o(1).
\]

Put $R_k$ in $B$. From each piece also put in $B$ every point whose $D$-neighborhood exits the piece. For a tile of shape $F_i$ this adds at most $(\delta+\tau |D|)|F_i|$ points, since each hole in the tile is charged at most $|D|$ times. Summing over tiles meeting $E$ gives the density estimate. Each remaining component lies in one piece. Fix an order on each $F_i$ and use the order translated by the tile center to pick the least element of each component. Bounded exploration finds this root.
\end{proof}

\section{Conditional distributions and auxiliary colorings}\label{sec:layers}

Let $Z$ have the unique Gibbs law for a translation-covariant finite-range specification on a finite alphabet. This means that, given the exterior of a finite region $C$, its conditional law is prescribed by a kernel depending only on the labels in $CD_0\setminus C$, for some fixed finite symmetric $D_0\ni e$. Local admissibility constraints, when present, are included in the range. Uniqueness is among all solutions of the specification, including nonstationary ones. Translation covariance then gives stationarity.

\begin{lemma}\label{lem:unique}
For any real cylinder function $v$ and $\zeta>0$ there is a finite $J\ni e$ containing its window such that
\[
 \left\|\mathbb E[v(Z)\mid Z_{G\setminus J}]-\mathbb E v(Z)\right\|_\infty\le\zeta.
\]
The field is mixing of all orders. Independent finite products of such fields are again unique Gibbs fields for the product specification.
\end{lemma}

\begin{proof}
If the bound fails along an exhaustion of $G$, condition on positive-probability events off the exhausting sets for which the mean deviates by more than $\zeta$ in one fixed direction, passing to a subsequence. A weak limit of the conditional laws still obeys every finite conditional identity tested against exterior cylinder functions. Indeed, each conditioning event eventually lies outside the region in the identity, and the kernel is local, so the identity passes to the limit. Local admissibility persists by closedness. The limit contradicts uniqueness.

In a product of widely separated translates of bounded cylinders, condition the first against the exterior of a translated $J$ containing its window. All the other factors are exterior-measurable once the relative translations leave a suitable finite set. Repeating the estimate and then approximating arbitrary events by cylinders proves mixing of all orders.

Finally, for any solution of the product specification, the conditional law of one layer given all the others solves its own specification almost surely. To see this, integrate the product kernel against an exterior cylinder in that layer and an arbitrary cylinder on the remaining layers. Integration over the other layers inside the region factors out the conditional expectation in the chosen layer. The countably many cylinder identities suffice. By uniqueness the conditional law is constant, giving the asserted product law.
\end{proof}

We use proper colorings to randomize Lemma~\ref{lem:separator} while retaining the preceding hypotheses. Write $d$ for any fixed proper left-invariant metric on $G$ and $d(A,B)=\min_{x\in A,y\in B}d(x,y)$ for nonempty finite sets.

\begin{lemma}\label{lem:color}
On a Cayley graph of finite degree $L$ the uniform proper coloring specification with $q>3L+1$ colors has a unique Gibbs law. Given $a>0$, one can choose the palette large enough that the following holds for every local observation $V$ of a finite product of independent such layers and independent finite iid layers, using this choice for each graph. Write
\[
 \Delta_V(A,B)=
 \|\mathcal L(V_A,V_B)-\mathcal L(V_A)\otimes\mathcal L(V_B)\|_{\rm TV}.
\]
For $|A|+|B|\le r$ one has $\Delta_V(A,B)\le C_r e^{-a d(A,B)}$. Also $\sum_{g\in G}\Delta_V(A,gB)<\infty$ for fixed finite $A,B$.
\end{lemma}

\begin{proof}
A proper coloring exists by greedily coloring an enumeration. Uniform fillings in exhausting finite regions with such an exterior have weak limit points satisfying the specification, by locality. If $L=0$ this gives iid colors. Otherwise put $\theta=L/(q-L)$.

Couple the uniform filling laws in the same finite region with two admissible exteriors. Starting with the given marginals, repeatedly choose a uniform site in the region and use a maximal coupling of the two conditional laws there. Each marginal remains invariant. Ces\`aro averaging gives a stationary coupling of the updates. Changing one neighbor's color changes the uniform law on available colors by at most $1/(q-L)$ in total variation, since each allowed list loses at most one entry. By telescoping over differing neighbors and using stationarity, the probability $p_x$ of disagreement at each interior site satisfies
\[
 p_x\le\frac{1}{q-L}\sum_{y\sim x}p_y .
\]
Use $p_y\le1$ on the exterior. Iteration gives $p_x\le\theta^j$ whenever $x$ is at graph distance at least $j$ from the exterior. This proves uniqueness upon exhausting the graph and comparing the mixtures over exteriors on each fixed window.

For sets at graph distance $j\ge1$, condition on the exterior of the graph neighborhood of radius $j-1$ about $A$. Compare the conditional law on $A$ to its average over all such boundary conditions. A union bound gives $\Delta(A,B)\le |A|\theta^j$ for the color field. Infinite graph distance gives zero by taking arbitrarily large radii. If the edges have metric length at most $R$, take $q$ so large that $\theta\le e^{-aR}$ and $L\theta<1/2$. This gives the exponential estimate. Moreover at most $|A||B|\sum_{i=0}^j L^i$ translates $gB$ are at graph distance at most $j$ from $A$, giving summability. For iid layers the discrepancy vanishes for disjoint sets. Product laws give at most the sum of the discrepancies by independent couplings. An observation on a window $K$ replaces $A,B$ by $AK,BK$, losing at most $2\max_{u\in K}d(e,u)$ in metric separation. This proves both conclusions.
\end{proof}

\section{Correcting a law after removing rare outcomes}\label{sec:trim}

Conditioning a product law on typical outcomes usually changes its low-order marginals. We restore those marginals by changing the density on the retained set. The size of the correction is controlled by a projection kernel.

\begin{lemma}\label{lem:trim}
Let $\mu$ be a product of at most $m$ finite probability spaces, each positive atom in each factor having mass at least $p>0$. Let $V$ be the linear span of functions depending on at most $k$ coordinates, $0\le k\le m$. For a bad event $B_*$ put
\[
 L_k=\sum_{j=0}^k\binom mj p^{-j},
 \qquad u=\sqrt{L_k\mu(B_*)}.
\]
If $u<1/2$ there is a probability supported on $\operatorname{supp}\mu\setminus B_*$, agreeing with $\mu$ on the expectations of every function in $V$, at total variation distance at most $2u$ from $\mu$.
\end{lemma}

\begin{proof}
Work on the support of $\mu$ and write $P$ for the orthogonal projection onto $V$ in $L^2(\mu)$. Take real orthonormal bases with first vector $1$ in each factor. Products with at most $k$ nonconstant factors form a basis of $V$. At any single-coordinate atom the sum of squares of all basis values is the reciprocal of its mass, by Parseval applied to the normalized evaluation functional. Hence the sum of squares of the retained products at any support point is at most $L_k$. By Cauchy--Schwarz,
\[
 \|P(1_{B_*} f)\|_\infty\le\sqrt{L_k}\|1_{B_*} f\|_2\le u\|f\|_\infty .
\]
The equation $v=P(1_{B_*}(1+v))$ therefore has a solution in $V$ with $\|v\|_\infty\le u/(1-u)<1$, by geometric iteration. The density $(1+v)1_{B_*^c}$ is nonnegative and projects onto the constant $1$. This gives normalization and the desired expectations. Its total variation cost is bounded by $(\mu(B_*)+\|v\|_\infty)/2\le 2u$.
\end{proof}

Recall that $H_2(b)=-b\log b-(1-b)\log(1-b)$. If $\mu(B_*)\le e^{-cm}$ with $c>0$ fixed, take $k=\lfloor\epsilon m\rfloor$ for sufficiently small fixed $0<\epsilon<1/2$. Then
\[
 L_k\le\exp\bigl(m(H_2(\epsilon)+\epsilon\log(1/p))\bigr),
\]
since each weight $\epsilon^j(1-\epsilon)^{m-j}$ for $j\le\epsilon m$ is at least $e^{-mH_2(\epsilon)}$. Thus the correction has exponentially small cost.

\section{A single replacement with controlled entropy}\label{sec:step}

\begin{proposition}\label{prop:step}
Let $X_g=f((Z_{gu})_{u\in K})$, where $K$ is a finite window containing $e$ and $Z$ is a unique Gibbs field as above. Let $\mathcal S$ be uniformly sparse. Fix a finite list of cylinder indicators $\phi$ on the output alphabet and $\eta>0$. There exist stationary fields $X_t$, $0\le t\le1$, each a local observation of $Z$ augmented by independent finite iid layers and an independent proper coloring as in Lemma~\ref{lem:color}, with these properties.
\begin{enumerate}
\item Each $X_t$ has the law of $X$ on every $S\in\mathcal S$, and its support lies in that of $X$.
\item For every listed $\phi$, every point $x$ of each new support, and every sufficiently F{\o}lner $E$,
\[
 \left|\frac1{|E|}\sum_{g\in E}\phi(g^{-1}x)-\mathbb E\phi(X)\right|\le\eta .
\]
\item The topological entropy of $\operatorname{supp} X_0$ is at most $\eta$. The entropy rate varies continuously with $t$ and satisfies
\[
 h(X_t)\le t h(X)+\eta,\qquad h(X_1)\ge h(X)-\eta .
\]
\item The construction couples $X_t$ to $X$ with probability of disagreement at $e$ at most $1-t+\eta$. Two parameters $t,u$ admit a stationary coupling with disagreement at $e$ at most $|t-u|$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $s$ for the hidden alphabet size and $b$ for the output alphabet size. Put $h=h(X)$. Choose
$0<\lambda<\min(1/4,\eta/16)$ so small that
$H_2(\lambda)+\lambda\log b<\eta/8$.
Choose a finite $F'\ni e$ with $H(X_{F'})/|F'|\le h+\lambda$, using the entropy infimum formula and stationarity. We distinguish two scales. At the small scale we remove atypical fillings using Lemma~\ref{lem:trim}. At the large scale we replace the source on whole components while preserving the laws of the tested observations.

\medskip
\noindent\textbf{Typical fillings.}
Fix $0<\rho<\lambda$. Pull the listed indicators back to a common finite window $W\supseteq K$ of $Z$. Choose a finite $J\supseteq W$ such that conditioning off $J$ changes their means by at most $\rho/8$, using Lemma~\ref{lem:unique}. Choose one deterministic separator $T$ from Lemma~\ref{lem:separator} for $D_0$, with component size bound $M$ and density bound $\rho/(16|J|)$. Thus for some finite $L\supseteq J$ and $d>0$, the bound $|T\cap C|\le \rho |C|/(16|J|)$ holds whenever $|CL\setminus C|\le d|C|$. Decrease $d$ so that
\[
 d<\rho/(16|J|),\qquad (1+d)(h+\lambda)\le h+2\lambda .
\]

Fix such a $C$, of size $m$. Call a filling typical if for all listed indicators
\[
 \left|\frac1m\sum_{g:\,gW\subseteq C}\phi(g^{-1}X)-\mathbb E\phi(X)\right|\le\rho.
\]
These sums use only labels on $C$. Given the exterior of $C$ and the labels in $T\cap C$, the fillings on the $D_0$-components of $C\setminus T$ are independent. Indeed, each conditional law given all other components depends only on the fixed boundary. Iteration gives factorization. Each component has at most $M$ sites. There are finitely many rooted connected shapes of that size up to translation and finitely many assignments on their boundaries. Consequently all positive conditional atom masses are at least a common $p>0$.

For all but at most $|J|(|CJ\setminus C|+|T\cap C|)\le\rho m/8$ centers $g\in C$, the entire $gJ$ lies in $C\setminus T$. At these centers the conditioning uses only coordinates outside $gJ$, so the conditional means differ from their targets by at most $\rho/8$. Counting omitted terms as zero, the means of the normalized sums differ from their respective targets by at most $\rho/4$.

Changing one component changes each average by at most $M|W|/m$. Reveal the at most $m$ independent component fillings successively. Each Doob martingale increment has conditional range of length at most $M|W|/m$. For a centered random variable of range length $b'$ its log moment generating function has second derivative at most $(b')^2/4$, since this derivative is the variance under exponential tilting. Integration twice and the exponential Markov inequality therefore give a two-sided tail at deviation $\rho/2$ bounded by $2\exp(-m\rho^2/(2M^2|W|^2))$. Summing over the fixed list bounds the conditional failure probability by $e^{-cm}$ for some $c>0$ and all large $m$.

Now choose $0<\epsilon<1/2$ small enough to apply Lemma~\ref{lem:trim} with this $p,c$ and to have
$H_2(\epsilon)+\epsilon\log s<\lambda$.
A marginal on at most $\epsilon m$ hidden sites involves at most that many components under the conditioning. Hence the lemma gives a probability on typical fillings preserving every such marginal, at total variation cost at most $\lambda$ for large $m$. Average over the labels on $T\cap C$ with their original probabilities given the exterior. This gives the \emph{high} law on $C$. It retains all those marginals given the exterior and lies within $\lambda$ of the original conditional law. Its support consists of typical fillings of positive original conditional probability. These choices need only the exterior assignment on $CD_0\setminus C$, since the original conditional law on $C$ has precisely that dependence.

Apply Carath\'eodory's theorem to the vector of all indicator functions for the specified marginals under the high law. We obtain a \emph{low} law on at most
\[
 1+\sum_{0\le j\le\epsilon m}\binom mj s^j
 \le 2\exp\bigl(m(H_2(\epsilon)+\epsilon\log s)\bigr)
\]
of those typical fillings. It preserves the same marginals. Fix $m_0$ large enough for all the preceding conclusions and for $\log(2m)/m\le\lambda$ when $m\ge m_0$.

\medskip
\noindent\textbf{The outer partition.}
Choose a finite $F\ni e$ such that every translate of every $SK$, $S\in\mathcal S$, meets each $xF$ in at most $\epsilon |F|/(1+d)$ sites. This is possible since right thickening by $K$ preserves uniform sparsity, by applying the sparsity estimate to the finitely many right translates $Fk^{-1}$ of right F{\o}lner sets. Take a finite symmetric neighborhood
\[
 D\supseteq D_0\cup L\cup F^{-1}\cup (F')^{-1}\cup K^{-1}K,\qquad |D|\ge(1+d)m_0 .
\]
Choose $0<\beta<1/2$ so small that, with $\omega=\beta(1+|D|/d)$,
\[
 \omega<\rho,\qquad H_2(\beta)+\omega(\log s+\log b)<\lambda .
\]
Use Lemma~\ref{lem:separator} for $D,\beta$, with a fresh independent proper coloring from Lemma~\ref{lem:color}. Write $B$ for the separator. Each complementary component $C$ has boundary $CD\setminus C$ contained in $B$. Call it good if $b_C=|CD\setminus C|\le d|C|$. Then $m=|C|\ge m_0$ since $|CD|\ge|D|$, and $|CL\setminus C|\le dm$. For every translate $U$ of $SK$,
\[
 |U\cap C|\,|F|\le\sum_{x\in CF^{-1}} |U\cap xF|
 \le |CD|\,\epsilon |F|/(1+d).
\]
Thus every good component meets $U$ in at most $\epsilon m$ sites. Fix the filling laws separately for each rooted good shape and boundary assignment by first translating the root to $e$. This is why the small-scale separator $T$ can be chosen deterministically. It is used in the coordinates of the rooted shape.

\medskip
\noindent\textbf{Replacement and coupling.}
Keep the original hidden labels on $B$ and on bad components. Conditional on the partition and the labels on $B$, the original component fillings are independent, with their exterior-boundary laws. This follows on finite lists of components by conditioning successively on the whole exterior of one component, since the partition is independent of $Z$.

In each good component couple the high law maximally to the actual filling, by sampling from the coupling conditional on its original word. Sample the low law independently given the boundary. With probability $t$ choose the high filling and otherwise the low one, using independent switches at the roots. These operations need only finite iid layers. Indeed all rooted shapes, boundary and filling words range over finite sets up to translation, so a site may carry a tuple of random draws for every possible input of each table. The chosen word is locally readable since the components have uniformly bounded size. Apply $f$ to the resulting hidden field to obtain $X_t$.

All requested laws on $S$ are preserved by conditional independence and agreement on $SK$ inside each component. It suffices to check finite subsets. Each new finite pattern of positive probability also had positive original probability, since it involves finitely many components and every selected filling was allowed with positive conditional probability. Thus support only shrinks. Each $gK$ meets at most one complementary component, by $K^{-1}K\subseteq D$. The probability of disagreement with $X$ there is at most $1-t+t\lambda$. Using nested switches with shared fillings for two parameters bounds their disagreement by $|t-u|$. A stationary disagreement probability $v$ at one site bounds the entropy difference by $H_2(v)+v\log b$, by recording the error indicators and corrected symbols in either direction. This proves continuity and the lower bound at $t=1$.

\medskip
\noindent\textbf{Uniform frequencies.}
Call a component meeting $E$ complete if $CD\subseteq E$. Incomplete components occupy $o(|E|)$ sites of $E$, uniformly over partitions. Indeed a path of uniformly bounded length from each such site reaches an exterior point, so only a fixed finite enlargement of the boundary is involved. For complete components $\sum_C b_C\le |D||B\cap E|$. The fraction outside complete good components is therefore at most $\omega+o(1)$. A complete good component omits at most $|W|d|C|$ centers in the typicality test. Summing the estimates gives error at most
$\rho+|W|d+\omega+o(1)<\eta$ for sufficiently F{\o}lner $E$. This passes to every point of the support by closedness of the finite-window inequalities.

\medskip
\noindent\textbf{Cost of the two fillings.}
Record $B\cap E$, with at most $\exp(|E|H_2(\beta))$ possible patterns. The complete components can be identified by taking components in $E\setminus B$ and checking that their $D$-neighborhoods are contained in $E$. Record hidden and observed symbols directly at all exceptional sites outside complete good components. The combined normalized logarithmic cost so far is at most $\lambda+o(1)$.

On each complete good component record the root and switch. This costs at most $\log(2m)\le\lambda m$ in natural units. The root and the recorded boundary labels determine the low list. Its logarithmic size is at most $2\lambda m$. Each hidden filling determines the observed word inside $C$ since $K\subseteq D$. In particular at $t=0$ these records give a bound $4\lambda+o(1)$ on normalized log word counts throughout the support. This proves the topological entropy bound.

For high components, record the old \emph{observed} word on $C$, a failure flag for the maximal coupling and, on failure only, the new observed word. The data specifying the partition, roots and switches are independent of the old field. Conditional on those data the old words have individual entropy $H(X_C)$. Further conditioning on prior records can only lower the average entropy cost. The entropy covering inequality on intersections with translates of $F'$ gives
\[
 H(X_C)\le\frac{|C(F')^{-1}|}{|F'|}H(X_{F'})
 \le (1+d)(h+\lambda)m\le (h+2\lambda)m .
\]
The flags cost at most $\lambda m$ each by the choice of $m_0$, and the additional words cost in expectation at most $\lambda m\log b$ per high component. Here $m$ always denotes the size of the component being charged. In expectation a fraction $t$ of good sites use the high branch. The chain rule and the preceding bounds give
\[
 h(X_t)\le t h+7\lambda+\lambda\log b\le t h+\eta .
\]
No independence between the observed words on different components is required for this upper bound.
\end{proof}

\section{Passing to a strictly ergodic support}\label{sec:limit}

\begin{lemma}\label{lem:limit}
Starting with $X^{(0)}=X$ as in Proposition~\ref{prop:step},
apply that proposition successively with arbitrary switch parameters,
errors $\eta_j\to0$, and the first $j+1$ indicators in an enumeration
of all cylinders. At step $j$ preserve the original uniformly sparse
family and all laws on at most $r_j$ sites, with $r_j$ increasing
to infinity and at least the size of each tested window.
The laws converge to a strictly ergodic law with the prescribed
restrictions, mixing of all orders. If the initial hidden field
consists of finitely many independent iid and coloring layers
as in Lemma~\ref{lem:color}, the separation estimates hold with
the exponent chosen in common for all layers.
\end{lemma}

\begin{proof}
Each step is applicable by Lemma~\ref{lem:unique} and the closure
of local observations under composition. For each finite set,
its law is eventually constant. Compactness therefore gives a
unique weak limit $\mu$. Its support is contained in every stage
support because they are closed and nested. Finite marginals
determine the law even on an infinite tested set.

For a tested cylinder $\phi$ the integral at step $j$ agrees
with $\int\phi\,d\mu$ as soon as $\phi$ is listed. On the limit
support the averages over sufficiently F{\o}lner windows are then
within $\eta_j$ of this integral. Integrating against any invariant
probability on the support and sending $j$ to infinity proves
uniqueness. A proper nonempty closed invariant subset would carry
a different invariant law, proving minimality.

For any fixed number of cylinder events, choose $j$ with $r_j$
at least the sum of their window sizes. Their joint probabilities
at \emph{all} relative placements coincide with those at stage $j$.
That stage is mixing of all orders by Lemma~\ref{lem:unique}.
Thus the joint probabilities tend to the product as all pairwise
relative translations leave finite sets. Approximation by cylinders
extends this to measurable events. The same choice with $r_j\ge r$
transfers the whole estimate of Lemma~\ref{lem:color} for order
$r$, including the series over all translates of fixed windows.
\end{proof}

Taking the low branch $t=0$ at every step gives a limit of
topological entropy zero, since it lies in supports of topological
entropy at most $\eta_j$. This proves the zero rate assertion in
Theorem~\ref{thm:gibbs}. For positive rates the upper bounds on the
successive measure entropies alone would not give an upper bound
on the limit. Section~\ref{sec:positive} controls the changes of
symbols instead.

\subsection{The Koopman representation}

For any output in Lemma~\ref{lem:limit} with summable separation
bounds and product laws $p$ on all sets of at most six sites, let
$V=L^2_0(\mu)$ over the complex numbers, with
$U_gv(x)=v(g^{-1}x)$. We claim that $V$ is equivalent to
$\mathcal H=\bigoplus_{n\ge1}\ell^2(G)$ with the left regular actions.

For a centered cylinder function $v$ we have
$\sum_g|\langle v,U_gv\rangle|<\infty$ by summability.
The map $\delta_g\mapsto U_gv$ thus extends to a bounded
intertwiner on $\ell^2(G)$, since its Gram matrix has uniformly
summable absolute row and column sums. Take a countable dense list
of such functions and scale the corresponding maps by positive
numbers so that their norms are at most $2^{-n}$. Their sum on
$\mathcal H$ gives a bounded intertwiner with dense range in $V$.
Polar decomposition of its adjoint embeds $V$ in $\mathcal H$.

For the reverse inclusion fix $b\ne e$. Among triples $\{e,b,c\}$
with $c\notin\{e,b\}$ at most one has a nontrivial left stabilizer.
A nonidentity element preserving the triple would act by a
three-cycle, making the triple a subgroup of order three with
$c=b^2$. Each translation orbit has at most three representatives
containing $e$. Choose infinitely many inequivalent triples with
trivial stabilizer. Fix a real function of $p$-mean zero and
$p$-variance one. Products of this function over the translates of
the chosen triples form an orthonormal family in $V$, since two
distinct triples together use at most six sites and some site occurs
just once. Translation therefore gives an embedding of $\mathcal H$
in $V$.

Write $V\simeq\mathcal H\oplus W$. The first embedding implies
$\mathcal H\simeq W\oplus W'$ for some $W'$. Since $\mathcal H$ is
equivalent to its countable direct sum, it absorbs an extra copy of
$W$ by reindexing. This proves the claim.

\section{Positive entropy and Bernoulli generators}\label{sec:positive}

At positive entropy we realize the successive replacements on one
probability space with summable probabilities of change at the identity.
This gives a factor map at the limit.

\subsection{The cost of the low filling}

Let $p$ be the one-site law of the current observation $X$ on $A$.
Write
\[
  c(p)=1-\sum_{b\in A}p_b^2
\]
for the disagreement probability of two independent draws from $p$.
Include all singletons among the observation sets.

\begin{lemma}\label{lem:collision}
In Proposition~\ref{prop:step} the stationary coupling to the original
process may be chosen so that, simultaneously with the conclusions
there,
\begin{equation}\label{eq:collision}
  \Pr\{(X_t)_e\ne X_e\}\le (1-t)c(p)+\eta .
\end{equation}
\end{lemma}

\begin{proof}
Use the construction of Proposition~\ref{prop:step}, with $K$ the
observation window containing $e$. Include $K^{-1}K$ in the outer
neighborhood $D$ and take the minimum good component size large enough
that the preserved hidden marginals include every set of at most
$|K|$ sites in a good component. These are finite requirements after
the marginal fraction has been fixed. The window $K$ meets at most one
component of the complement of the separator $B$.

Condition on the outer partition, including its roots, and on the old
hidden labels on $B$. Let $r$ be the conditional distribution of $X_e$.
If $K$ meets a good component, the low filling, drawn independently of
the old filling given this information, gives a new observed symbol
with conditional law $r$. Indeed the hidden sites in $K\cap B$ are
fixed and the remaining sites of $K$ are covered by the marginal
constraints. The conditional disagreement on that branch is $c(r)$.
The high filling disagrees with the old filling with conditional
probability at most $\eta$ by maximal coupling. If $K$ meets no good
component there is no change. Since the switch is independent,
averaging gives the bound $(1-t)\mathbb E c(r)+t\eta$.
Concavity and $\mathbb E r=p$ prove~\eqref{eq:collision}.
\end{proof}

\subsection{Generating the auxiliary colors from independent labels}

\begin{lemma}\label{lem:iidcolors}
The coloring in Lemma~\ref{lem:color} can be realized equivariantly
as a measurable function of an iid field.
\end{lemma}

\begin{proof}
On the graph of degree $L$ use $q>3L+1$ colors. At each integer
time and each vertex independently sample a continuous uniform priority
and a uniform random permutation of the colors, independent of one
another. Select vertices whose priorities are strictly smallest in
their closed neighborhoods. Simultaneously at the selected vertices
take the first color in the local permutation absent from the current
neighbors. Keep all other colors unchanged.

The selected vertices form an independent set. The update preserves
the proper coloring Gibbs law since, given the priorities, the updates
at any finite subset of selected sites resample their conditional law
given its complement. This suffices for an infinite update by testing
the output on finite windows.

Run two chains with common randomness independent of their initial
states. If $k$ neighbors of a vertex disagree, the two lists of allowed
colors differ in at most $2k$ entries in symmetric difference. The
first color of their union in the shared permutation is uniform there.
If it lies in their intersection the updates agree. Thus, given
selection and the current states, the disagreement probability is at
most $2k/(q-L)$. Selection at a vertex has probability $1/(L+1)$
independently of the current states. It follows that the supremum
over vertices of the disagreement probabilities contracts at each
step by a factor at most
\[
  \theta=1-\frac{1}{L+1}\left(1-\frac{2L}{q-L}\right)<1 .
\]
The estimate also holds for improper initial states.

Start with a constant color at time $-n$ and use the common updates
up to time zero. Comparing horizons $n$ and $n+1$ gives a probability
at most $\theta^n$ of disagreement at any given site, because the
older chain at time $-n$ is independent of the next $n$ updates.
The outputs stabilize almost surely at every site. This limit is an
equivariant function of the iid time stacks. Comparing instead with
a chain started independently in the Gibbs law shows convergence to
that law on every finite window. The limit therefore has the required
distribution.
\end{proof}

\subsection{Summable changes}\label{subsec:summable}

\begin{proposition}\label{prop:positive}
Let $X$ be a local observation of a finite-alphabet unique Gibbs
source as in Proposition~\ref{prop:step}. Suppose $h=h(X)>0$ and
let $\mathcal S$ be uniformly sparse. For $0<a<h$ and $\xi>0$
there is a stationary coupling with a process $Y$ of entropy $a$
matching the prescribed restriction laws and satisfying
\begin{equation}\label{eq:positive}
 \Pr(Y_e\ne X_e)\le c(p)(1-a/h)+\xi .
\end{equation}
The support of $Y$ is a strictly ergodic subshift of the support of
$X$ and the mixing conclusions of Lemma~\ref{lem:limit} hold.
The coupling is a factor of the original hidden source augmented by
independent iid randomness.
\end{proposition}

\begin{proof}
Choose
\[
  h_0=h,\qquad h_j\downarrow a\ \text{strictly},\qquad
  (h_1-a)/a<\xi/2 .
\]
Choose errors $\eta_j>0$ for $j\ge0$ with
\[
  \eta_j<\min\{a,h_j-h_{j+1}\},\qquad
  \sum_{j\ge0}(1+1/a)\eta_j<\xi/2 .
\]
Starting from $X^{(0)}=X$, suppose the current observation $X^{(j)}$
has entropy $h_j$. At step $j$ test the first $j+1$ cylinder
indicators in an enumeration. In addition to the original family,
preserve all restrictions of size at most $r_j$, where $r_j$ increases
to infinity and dominates the sizes of the tested windows, two, and
any prescribed fixed order. Thus the one-site law stays equal to $p$.
Use Proposition~\ref{prop:step} and Lemma~\ref{lem:collision}
with tolerance $\eta_j$.

Entropy varies continuously along this step. For two stationarily
coupled processes on $A$ with disagreement probability $u$ at the
identity, the absolute difference of their rates is at most
$H_2(u)+u\log |A|$. In either direction one can specify a finite word
given the other by recording the indicators of disagreement and the
corrected symbols. Subadditivity gives this bound per site, and
passage along a F{\o}lner sequence proves the rate bound. Apply it to
the coupling of two switches in Proposition~\ref{prop:step} and let
their parameters approach one another.

The entropy at $t=1$ is at least $h_j-\eta_j>h_{j+1}$, while at
$t=(h_{j+1}-\eta_j)/h_j$ it is at most $h_{j+1}$. Consequently
we can choose $t_j$ with output entropy $h_{j+1}$ and
\[
  1-t_j\le \frac{h_j-h_{j+1}+\eta_j}{h_j}.
\]
Take that output as $X^{(j+1)}$. Each step uses fresh independent
layers and the actual current hidden field. At any finite stage the
observation is local in the original field and finitely many such
layers, whose product remains a unique Gibbs field. We can realize
all stages on the product of the original source and the successive
auxiliaries. Write $u_j=\Pr\{X^{(j+1)}_e\ne X^{(j)}_e\}$. Then
\begin{align*}
  \sum_{j\ge0}u_j
  &\le c(p)\left(\frac{h-h_1}{h}+\frac{h_1-a}{a}\right)
          +\sum_{j\ge0}(1+1/a)\eta_j\\
  &<c(p)(1-a/h)+\xi .
\end{align*}

By stationarity, countability and the first Borel--Cantelli lemma,
almost surely every coordinate is eventually constant. The limit
$Y$ is an equivariant measurable function of the product source,
defined on an invariant conull set. The displayed sum bounds
$\Pr\{Y_e\ne X_e\}$. Its tails bound the corresponding probabilities
for $Y$ and $X^{(j)}$, so the entropy continuity estimate gives
$h(Y)=a$. Every prescribed restriction law passes to the limit on
finite cylinders and hence on the entire restriction. The supports are
nested, the frequency errors vanish, and each tested mean is preserved
from the first step testing it. Lemma~\ref{lem:limit} therefore gives
strict ergodicity, topological entropy $a$ and the stated mixing
properties.

Use independent stacks as in Lemma~\ref{lem:iidcolors} for all
coloring layers. The countably many iid layers together form one
iid field with a standard probability space as base. This proves the
factor assertion.
\end{proof}

\subsection{The Bernoulli conclusion}\label{subsec:bern}

For a local observation $X$ of an iid field, Proposition~\ref{prop:positive} realizes $Y$
as a factor of a Bernoulli shift. The following argument applies to
any such factor with mixing of all orders and one-site law $p$
such that $\Pr(Y_e=Y_b)<1$ for every $b\ne e$. We preserve all
two-site laws, so this condition follows from the hypothesis in
Theorem~\ref{thm:gibbs}.

We check essential freeness, including the case of groups with
nontrivial finite conjugacy classes. Fix $g\ne e$ and an integer
$k\ge1$. A point fixed by $g$ has equal symbols at $x$ and $gx$
for every $x$. If the conjugacy class of $g$ is finite, some $b\ne e$
satisfies $x^{-1}gx=b$ for infinitely many $x$. Choose $k$ such
centers with pairwise separations tending to infinity, by successively
avoiding finite sets. Their pairs are translates of the fixed window
$\{e,b\}$. Mixing of all orders bounds
the probability of being fixed by $g$ by $\Pr(Y_e=Y_b)^k$.

If the conjugacy class is infinite, we can choose $k$ pairs with all
$2k$ sites mutually separated outside any prescribed finite symmetric
neighborhood $F$ of $e$. At a new center $x$ require $x^{-1}gx\notin F$
and avoid the finitely many positions putting $x$ or $gx$ in $zF$
for any previously chosen site $z$. Infinitely many conjugates remain
available. Letting $F$ exhaust $G$ and applying mixing to the individual
sites gives the bound $(\sum_{v\in A}p_v^2)^k$ by summing over the possible equal letters
in each pair. Sending $k$ to infinity gives zero in both cases.
Countability of $G$ proves essential freeness.

By the Ornstein--Weiss theorems for countably infinite amenable
groups, an essentially free factor of a Bernoulli shift is Bernoulli,
and Bernoulli shifts of equal entropy are measurably isomorphic
\cite{OW}. For the factor implication see also the references to
Part~III of \cite{OW} in \cite[Section~4]{Hayes}. Thus the name
system is isomorphic to any prescribed Bernoulli action of entropy
$a$. Pulling back the coordinate partition at $e$ gives law $p$ and
the required joint laws on the observation sets. Its translates
generate because the coordinate maps generate the Borel sigma field
of the subshift.

This finishes Theorem~\ref{thm:gibbs}. Applying it to the iid
process of law $p$, preserving at least six-site laws and using
Section~\ref{sec:limit}, gives (3) from (1) and all the additional
conclusions in Theorem~\ref{thm:sparse}.

\section{Exact finite marginals and entropy density}\label{sec:finite}

A finite collection of local statistics can be imposed exactly,
even when we want to stay close to a given invariant measure.
Let $|A|\ge2$, let $\mathcal M$ be the invariant probabilities on
$A^G$, and let $\Phi:A^G\to\mathbb R^k$ depend only on a finite
window $F$. Write
\[
 P(\mu)=\int\Phi\,d\mu,\qquad
 C=P(\mathcal M),\qquad
 H^*(z)=\max_{P(\mu)=z} h(\mu)\quad(z\in C).
\]
The maximum exists by compactness and the entropy infimum formula.
Taking $\Phi$ to consist of all $F$-word indicators gives the
problem of extending a prescribed finite marginal. Relative interior
below refers to the affine hull of $C$.

\begin{proposition}\label{prop:finite}
For $z$ in the relative interior of $C$, the entropy rates realized
by invariant laws with $P(\mu)=z$ and uniquely ergodic support are
exactly
\[
 [0,H^*(z)).
\]
More precisely, if $P(\mu)=z$, $0\le a\le h(\mu)$ and $a<H^*(z)$,
every weak$^*$ neighborhood of $\mu$ contains a law with the same
statistics $z$, entropy exactly $a$ and strictly ergodic support.
One may require mixing of all orders, the fixed-order exponential
estimates of Theorem~\ref{thm:gibbs}, and a Bernoulli action if $a>0$.
\end{proposition}

\begin{proof}
We first exclude the upper endpoint. Suppose that a maximizing
law $\lambda$ omits a word $w$ on a nonempty finite set $L$.
Independently of a sample $X$ from $\lambda$, choose a stationary
packing of pairwise disjoint $gL$ with center set $J$ of positive
intensity $c$. For example, select the strict local minima of iid
continuous marks on the graph joining centers whose translates
intersect. At each selected center independently overwrite its word
by $w$ with probability $t$, leaving all other letters unchanged.
Write $Y$ for the result and $\lambda_t$ for its law.

Given $J$ and $Y_E$, the switches at centers $g\in J$ with
$gL\subset E$ are known, since $X$ almost surely omits $w$ on every
translate. Write $N_E$ for the number of such centers. Given $J$,
the original word $X_E$ and these switches have joint entropy,
averaged over $J$, equal to
$H(X_E)+\mathbb E N_E\,H_2(t)$, where $H_2$ is binary entropy.
Recovering them from $Y_E$ and $J$ requires only the erased
letters and the letters on tiles meeting both $E$ and its complement.
The latter sites in $E$ lie in the inner boundary for $L^{-1}L$.
Hence on right F{\o}lner windows,
\[
 H(Y_E)\ge H(Y_E\mid J)
 \ge H(X_E)+\mathbb E N_E\big(H_2(t)-t|L|\log |A|\big)-o(|E|).
\]
As $\mathbb E N_E/|E|\to c$, the entropy gain is at least
$cH_2(t)-O(t)$. The change $v=P(\lambda_t)-z$ has norm $O(t)$ by
the union bound on $F$. If $v\ne0$, choose a law with statistics
$z-rv/\|v\|$ for a fixed sufficiently small $r>0$. Mixing it into
$\lambda_t$ with weight $\|v\|/(r+\|v\|)$ restores $z$ at entropy
cost $O(t)$ by concavity. For $v=0$ no correction is needed.
This contradicts maximality for small $t$. Thus every maximizer
has full support, and the full shift has multiple invariant laws.

For realization, fix $\mu,a$ as in the proposition. Choose a finite
$E\supset F\cup\{e\}$ and $\gamma>0$ such that matching the
$E$-law of $\mu$ to within $\gamma$ in total variation suffices
for the given neighborhood. By mixing a small amount of a maximizer
into $\mu$ we obtain $\mu_0$ with statistics $z$, entropy strictly
above $a$ and $E$-law within $\gamma/4$ of the original.

We construct a continuous family $\nu_v$ over a small closed
relative ball $D$ centered at $z$, with $P(\nu_v)=v$, full support,
entropy strictly above $a$ and $E$-law within $\gamma/2$ of the
original. Take a simplex in $C$ of full relative dimension containing
$z$ in its relative interior, and choose invariant lifts of its
vertices. Mix each lift with a common large weight of $\mu_0$.
The statistics form a smaller homothetic simplex about $z$.
Next mix a sufficiently small common weight of uniform iid measure
into all these laws. The new simplex still contains $z$ in its
relative interior. Concavity and the choices of weights ensure
the required entropy and proximity bounds. Take $D$ inside this
simplex and interpolate its lifts by barycentric coordinates.
In dimension zero the simplex and ball consist of the point $z$.
The same construction with a small uniform iid part, starting from
any lift of $z$ and omitting the entropy requirement, also shows
$H^*(z)>0$.

We approximate this family by local observations of iid fields.
Fix a finite left F{\o}lner shape $W$ and at each site $c$ take an
independent mark and an independent word of law
$(\nu_v)_{W^{-1}}$, independently across all sites.
At $x$ choose the center $c$ of smallest mark in $xW$, breaking
ties by a fixed ordering of $W$ relative to $x$. Read the letter
at $c^{-1}x$ from the word at $c$. Denote the resulting stationary
law by $\sigma_v$. For continuous uniform marks, all $x\in E$
choose the same center with probability at least
\[
 \frac{|\bigcap_{x\in E}xW|}{|\bigcup_{x\in E}xW|}.
\]
This tends to one by left invariance. Once $W$ is fixed, a large
finite uniform alphabet of marks gives arbitrarily small additional
error by bounding the probability of a tie on the union. Thus
$\sigma_v$ uses a finite iid alphabet and its $E$-law approximates
that of $\nu_v$ arbitrarily well, uniformly in $v$, by stationarity
of $\nu_v$. All finite probabilities depend continuously on $v$.

Conditional on the marks, any finite sample splits into independent
subwords, one for each chosen center. Each has full support and
entropy at least its size times $h(\nu_v)$ by the infimum rule.
This proves full support of $\sigma_v$ and
$h(\sigma_v)\ge h(\nu_v)>a$.
Choose the uniform approximation error below $\gamma/2$ and small
enough that $\|P(\sigma_v)-v\|$ is less than the radius of $D$
in positive dimension. The continuous map
\[
 v\longmapsto z+v-P(\sigma_v)
\]
sends $D$ into itself. In dimension zero this is automatic.
Brouwer's fixed point theorem gives a parameter with
$P(\sigma_v)=z$. Apply Theorem~\ref{thm:gibbs} to this observation
at rate $a$, preserving all laws on sets of size at most
$\max(2,|E|)$. This preserves the entire $E$-law and proves
the claim.
\end{proof}

\begin{corollary}\label{cor:density}
For every $\mu\in\mathcal M$ and $0\le a\le h(\mu)$ with
$a<\log|A|$, there are invariant laws converging weak$^*$ to $\mu$
with strictly ergodic supports and entropy exactly $a$ throughout.
They may have all the additional properties of
Proposition~\ref{prop:finite}.
\end{corollary}

\begin{proof}
Take $\Phi$ constant, so $H^*=\log |A|$.
\end{proof}

In particular, allowing the rates to approach $\log|A|$ at the
uniform iid law gives entropy density among all invariant laws.
{\L}\k{a}cka and Mroczek~\cite{LM} prove entropy density of laws
on uniquely ergodic subsystems among ergodic measures for full
shifts over amenable residually finite groups. Here the group need
only be countably infinite and amenable. The proof also gives
approximation inside each relative-interior fiber of finite local
statistics.

\section{The boundary of the joining region}\label{sec:necessity}

Throughout the joining argument $U$ has iid law $q^G$ on a finite
alphabet $B$, and $Y$ is stationary with one-site marginal $p$.
Both marginals have full support on their respective alphabets.
Write $Q$ for the joint law of $(U_e,Y_e)$ and $\mu$ for the law of
$Y$. We use stationary joinings, which need not be ergodic.

\begin{proposition}\label{prop:boundary}
If $\operatorname{supp}\mu$ is uniquely ergodic then $Q$ has full
support. Also $I(Q)\le h(Y)$, with strict inequality whenever
$h(Y)>0$.
\end{proposition}

\begin{proof}
The compact support of the joining projects onto the full shift
$B^G$. If $Q(b,c)=0$, lift the constant point $b^G$ to that support.
Its second coordinate omits $c$ everywhere. The orbit closure of
that coordinate supports an invariant probability, contradicting
uniqueness since $p(c)>0$.

For any finite $F$,
\[
 H(Y_F)\ge I(U_F;Y_F)
 = |F|H(q)-H(U_F\mid Y_F)\ge |F|I(Q).
\]
Now assume $h(Y)=I(Q)$. The normalized conditional entropies
$H(U_E\mid Y_E)/|E|$ tend to $H(U_e\mid Y_e)$ along right
F{\o}lner sets, by the same inequalities. Their limit is their
infimum, by the conditional covering inequality of
Section~\ref{sec:setup}. Thus equality holds in
\[
 H(U_F\mid Y_F)\le \sum_{g\in F}H(U_g\mid Y_F)
 \le \sum_{g\in F}H(U_g\mid Y_g)
\]
for every $F$. Equivalently, given $Y_F$, the law of $U_F$ is
$\bigotimes_{g\in F} Q(\,\cdot\mid Y_g)$ almost surely. Indeed the
difference of the two ends is the expected relative entropy
against this conditional product.

If $I(Q)>0$, there is a real function $v$ on $B$ of $q$-mean zero
such that $f(c)=\mathbb E[v(U_e)\mid Y_e=c]$ is nonconstant.
Multiply $v$ by a small positive constant to have $\|v\|_\infty<1$.
Independence and the conditional product formula give
\[
 1=\mathbb E\prod_{g\in F}(1+v(U_g))
   =\mathbb E\prod_{g\in F}(1+f(Y_g)).
\]
But $\sum_c p(c)\log(1+f(c))<0$ by strict concavity.
Unique ergodicity makes the averages of this continuous log
function converge to that negative number uniformly on the support.
The final product therefore tends to zero uniformly, a contradiction.
\end{proof}

In particular, the strict information bound does not require an
invertible channel matrix. The logarithmic test detects any
nonconstant conditional expectation, even for rectangular channels.

\section{One low-entropy law for several channels}\label{sec:books}

We combine the soft covering argument of information theory
\cite{Cuff} with an exact correction on the codeword side.

\begin{lemma}\label{lem:book}
Fix $R>0$ and finitely many laws $Q_i$ on $B_i\times A$, with
marginals $q_i,p$ and $I(Q_i)<R$. There is $\kappa>0$ such that for
all large $m$ there exists a law $\nu_m$ on $A^m$ with
\begin{enumerate}
\item product marginal $p^T$ for every $T\subseteq\{1,\ldots,m\}$ with
$|T|\le\kappa m$,
\item entropy at most $m(R+o(1))$,
\item for each $i$, a coupling with $q_i^{\otimes m}$ whose joint
law at each individual coordinate differs from $Q_i$ by $o(1)$ in
total variation, uniformly in the coordinate.
\end{enumerate}
\end{lemma}

\begin{proof}
Take $N=\lceil\exp(mR)\rceil$ independent words $V^1,\ldots,V^N$
of law $p^{\otimes m}$, and let $\lambda$ denote their empirical
law. Fix one index $i$ and temporarily omit it. Send a uniformly
chosen word through the product of the reverse channels
$W(b\mid c)=Q(b,c)/p(c)$. For $u\in B^m$ put
\[
 L(v,u)=W^{\otimes m}(u\mid v)/q^{\otimes m}(u).
\]
Its expectation in $v$ is one. Fix $I(Q)<r<R$ and truncate $L$
to zero above $\exp(mr)$. The expected discarded output mass is
$\Pr_{Q^{\otimes m}}\{\log L(V,U)>mr\}=o(1)$ by the law of large
numbers. For fixed $u$ the empirical mean of the truncated part has
variance at most $\exp(mr)/N$, since its truncated second moment is
at most $\exp(mr)$. Integrating the mean absolute deviation
against $q^{\otimes m}$ and charging the discarded mass and its
expectation shows that the conditional output law given the list
converges in mean total variation to $q^{\otimes m}$.

Choose a real orthonormal basis for $L^2(p)$ starting with $1$,
bounded in absolute value by $C\ge1$. Use the product basis
functions $\psi$ with between one and $k=\lfloor\kappa m\rfloor$
nonconstant factors. There are at most
$D_m=\sum_{j=0}^k\binom mj(|A|-1)^j$ such functions.
Set $d(v)=\sum_\psi\lambda(\psi)\psi(v)$.
Each coefficient has second moment $1/N$ about zero, so
\[
 \mathbb E\|d\|_\infty\le D_m C^k/\sqrt N .
\]
For small enough $\kappa>0$ this tends to zero exponentially
by the binomial entropy bound. Choose a deterministic list for each
$m$ on which this norm and all the preceding output errors tend
to zero, by minimizing their sum.

Write $b=\|d\|_\infty$. The probability
\[
 \nu_m=\frac{\lambda+(b-d)\,p^{\otimes m}}{1+b}
\]
has zero expectation on each selected basis function, hence the
required marginals. Its total variation distance to $\lambda$ is
at most $b$. The entropy of the mixture is at most
$\log 2+\log N+b m\log |A|$, proving the second assertion.

For each channel, the uncorrected pair at a given coordinate has
the channel law with input the corresponding marginal of
$\lambda$, which is within $b$ of $p$. Couple the chosen word to
$\nu_m$ with minimal error, and independently given the original
pair couple the channel output to $q^{\otimes m}$ with minimal
error. The probability of changing either \emph{whole word} is
$o(1)$, uniformly over the finite list. This proves the last
assertion.
\end{proof}

\begin{proposition}\label{prop:approx}
For $0<a<H(p)$ and finitely many $Q_i$ as above with $I(Q_i)<a$,
one can approximate their one-site laws arbitrarily well by
stationary joinings with iid processes of marginals $q_i$,
using the same strictly ergodic process $Y$ of entropy $a$ for
all $i$. This $Y$ satisfies Theorem~\ref{thm:sparse}, including
the sparse constraints.
\end{proposition}

\begin{proof}
Choose $a<R<H(p)$. Include in the list an extra law on $A\times A$
of marginals $p,p$ with information $(a+R)/2$. This is possible
by continuity on the segment between the product and diagonal
laws. We first build a preliminary process $V$ with
\[
 a<h(V)\le R+o(1)
\]
and arbitrarily small one-site errors for the enlarged list.
Here $R$ stays fixed as these errors go to zero.

Adjoin all sets of size at most $\max(k,6)$ to the sparse family, where $k$ is the requested order. Choose $F\ni e$ on which
each trace on every translate has at most $\kappa|F|/2$ sites,
using Lemma~\ref{lem:book}. Choose $D$ symmetric containing
$F^{-1}$, as large as needed. Use Lemmas~\ref{lem:separator}
and~\ref{lem:color} to make a stationary separator of arbitrarily
small density $\beta$. Call a complementary component $C$ good if
$|CD\setminus C|\le |C|$. On such a component $m=|C|\ge |D|/2$,
and double counting translates of $F$ gives
\[
 |S\cap C|\le(\kappa/2)|CF^{-1}|\le\kappa m
 \qquad(S\in\mathcal S).
\]
Independently given the partition, fill good components with
$\nu_m$ ordered relative to their roots. Use independent $p$-symbols
elsewhere. Each prescribed test has product law even conditional on
the partition. There are finitely many rooted shapes up to
translation. Independent finite labels at their roots suffice.
Thus $V$ is a local observation of a unique Gibbs source consisting
of the coloring and iid labels, and a measurable iid factor by
Lemma~\ref{lem:iidcolors}.

For each $i$, use the couplings of Lemma~\ref{lem:book} independently
on the good components, using independent $q_i$-symbols elsewhere
on the input side. The input is iid even given the partition.
The density of exceptional sites is at most
$(1+|D|)\beta$, by charging boundaries to separator sites as in
Proposition~\ref{prop:step}. Hence the joint law at the identity
is arbitrarily close to $Q_i$ by first increasing $|D|$, then
decreasing $\beta$. The same counting argument bounds $h(V)$. We
record the separator at rate at most $H_2(\beta)$, exceptional words
at rate at most $(1+|D|)\beta\log|A|$, and each good component
at cost at most $\log m+H(\nu_m)$ for its root and word.
Boundary components cost a vanishing rate. This gives the upper
bound. The information lower bound in the proof of
Proposition~\ref{prop:boundary}, which uses only independence of
the input, applied to the extra law gives $h(V)>a$ once the
approximation is sufficiently accurate.

Apply Proposition~\ref{prop:positive} to $V$ at rate $a$, preserving
the same sparse laws. The disagreement bound tends to zero by
letting $R$ decrease to $a$ and choosing all errors sufficiently
small for each $R$. Glue each preliminary joining to this coupling
by taking the input and $Y$ conditionally independent given $V$.
This is stationary by uniqueness of conditional laws up to null
sets on standard spaces. The one-site error increases by at most the
disagreement probability. The coloring used to construct $V$ was
independent of any further layers. Choose its palette for the
prescribed decay exponent as in Lemma~\ref{lem:color}. All finite
stages therefore enjoy the indicated separation estimates, which
pass to $Y$. The two-site laws are product, so the freeness and
Bernoulli argument of Section~\ref{subsec:bern} applies.
\end{proof}

\section{Exact joinings and optimal disagreement}\label{sec:exact}

We now turn finite approximations into exact joint laws, retaining
Bernoullicity of the joining itself.

\begin{lemma}\label{lem:convex}
Let $Y$ be a Bernoulli process in the sense of measurable isomorphism,
of positive entropy, and let $U$ have iid law $q^G$. Given finitely
many stationary joinings of $U,Y$, for any $\epsilon>0$ there are
one-site laws within $\epsilon$ of the respective one-site laws
such that \emph{every} point of their convex hull occurs in a
Bernoulli joining of the same processes. The realizations can use
a common $Y$ and input copies $U^w$ indexed by the convex weights
$w$, with $\Pr(U_e^w\ne U_e^{w'})\le\|w-w'\|_1$.
\end{lemma}

\begin{proof}
Represent $Y=f(V)$ isomorphically on a finite-alphabet iid shift
$V$ of equal entropy, by \cite{OW}. Pull the joinings back to
laws $\pi_i$ of $(U,V)$. For a vector of convex weights $w$ set
$\pi_w=\sum_i w_i\pi_i$. Choose a local predictor of $Y_e$ from
$V_F$ with error less than $\epsilon/3$, for a finite $F\ni e$.

Partition $G$ independently of these processes. Each $x$ chooses
the site of smallest iid continuous mark in $xL$. Here $L$ is a finite
left F{\o}lner set so invariant that
\[
 \frac{|\bigcap_{x\in F}xL|}{|\bigcup_{x\in F}xL|}>1-\epsilon/3 .
\]
Sites with the same choice form a cell. All of $F$ is in one cell
with probability greater than $1-\epsilon/3$, by looking at the
minimum on the union.

Use one iid field $V$ for all weights, independent of the marks. Given the centers and $V$,
at each center $c$ sample a word of first coordinates on its cell
from the conditional law under $\pi_w$ given the second coordinates
on that cell, using independent randomness between cells. In detail,
translate the cell back by $c^{-1}$ to a subset of $L^{-1}$.
The conditional word law is the mixture with weights $w_i$ of
the corresponding conditional laws under $\pi_i$, since all second
marginals coincide. Conditional on the centers alone, pairs on
different cells are independent and each cell has the prescribed
restriction of $\pi_w$. In particular $U^w$ has law $q^G$.

To couple all weights, use the exponential coupling of Angel and Spinka~\cite{AS}. Sample the mixture index using a common family of
independent mean-one exponentials $E_i$ at each center, minimizing
$E_i/w_i$ and ignoring zero weights. Break ties by index. For a given index use the same
conditional word draw across weights. Indeed the minimum rule has
law $w$, and for $w_iw'_i>0$ the probability both minima occur at $i$
is
\[
 \left(\sum_j\max\{w_j/w_i,w'_j/w'_i\}\right)^{-1}
 \ge \frac{\min(w_i,w'_i)}{\sum_j\max(w_j,w'_j)}
\]
by conditioning on $E_i$ and integrating. Summing gives agreement
at least $(1-u)/(1+u)$ for $u=\|w-w'\|_1/2$. This bounds the
disagreement at $e$ by $2u$.

All these variables are functions of common iid labels. Apply $f$
to $V$ to obtain the same $Y$ for every $w$. For any finite list
of weights the joint system is an iid factor, essentially free
since it projects onto $Y$, and hence Bernoulli by \cite{OW}.

The one-site table of $(U^w,Y)$ is affine in $w$. Indeed, given the centers,
only the cell containing $e$ supplies a first coordinate used in
$(U_e^w,f(V)_e)$. All other cells supply only second coordinates
of fixed law. Integration thus depends linearly on the restriction
of $\pi_w$ to that one cell.
On the event that $F$ lies in one cell, the pair consisting of
$U_e$ and the local predictor has exactly its law under $\pi_w$,
by stationarity. Replacing the predictor by $f$ costs less than
$\epsilon/3$ in each of the two comparisons. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:join}]
Necessity is Proposition~\ref{prop:boundary}. In the affine space
of tables with the fixed row and column sums, the positive tables
with $I(Q)<a$ form an open convex set by convexity of $x\log x$. For a compact subset $K$
of this region take finitely many closed small cubes inside the
region whose interiors cover $K$, using coordinates in that
affine space. The convex hull of their vertices contains $K$
with a positive margin. Small perturbations of the vertices within
the affine space preserve containment. The maximum of each unit
linear functional on the hull changes by at most the largest
displacement, so separation proves the claim. In dimension zero
the sole table is automatic.

Apply Proposition~\ref{prop:approx} to the vertices and then
Lemma~\ref{lem:convex}, keeping the combined perturbation below
the margin. Triangulate the perturbed polytope, for example by
barycentric subdivision of its faces. At each subdivision vertex
choose any convex representation by the perturbed tables and
interpolate the weights linearly on each simplex. The representations
agree on shared faces and give a continuous piecewise affine map
$Q\mapsto w(Q)$ on the polytope. This map is Lipschitz since
each segment splits into finitely many pieces with a common bound
on the slopes. Lemma~\ref{lem:convex} gives the asserted coupling.

For several input laws take one combined list in the approximation
step and use independent auxiliary labels for the different input
families over the same iid representation of $Y$. Any finite
collection together with $Y$ is again an essentially free iid
factor. In dimension zero use an independent input.
\end{proof}

\begin{corollary}\label{cor:cost}
For any real cost matrix $c$ the infimum of
$\mathbb E c(U_e,Y_e)$ over the joinings in Theorem~\ref{thm:join}
equals
\[
 \min\left\{\sum_{b,v}c(b,v)Q(b,v):
 Q\in\Pi(q,p),\ I(Q)\le a\right\}.
\]
It is unattained unless $c$ is a sum of a row function and a column
function. If both marginals are fair binary laws and $c$ is the
disagreement indicator, this infimum is the unique $d\in(0,1/2)$
with $H_2(d)=\log 2-a$.
\end{corollary}

\begin{proof}
Every feasible table of the closed problem is a limit of strictly
feasible positive ones, by mixing with the independent table.
A linear functional attaining its minimum on an open subset of
the affine space must be constant there. Testing a signed
two-by-two rectangle shows this is equivalent to the claimed
additive form. For fair bits the table is determined by the
disagreement probability $d$ and has information $\log 2-H_2(d)$.
\end{proof}

\subsection{Finite observations of fixed Bernoulli systems}

There is a useful extension of the last construction when both
processes are fixed and more than one site is observed. The map
of weights used in Lemma~\ref{lem:convex} may lose affinity, but a
continuous approximation suffices.

\begin{proposition}\label{prop:fixed}
Fix finitely many finite-alphabet stationary processes, each
isomorphic to a positive finite entropy Bernoulli shift. Let
$\mathcal J$ be their stationary joinings and let $P(\pi)$ be the
vector of integrals of finitely many continuous functions of the
joint configuration. If $z$ lies in the relative interior of
$P(\mathcal J)$, Bernoulli joinings are weak$^*$ dense in
$\{\pi\in\mathcal J:P(\pi)=z\}$.
\end{proposition}

\begin{proof}
Represent the processes by equivariant measurable maps of their
respective finite-alphabet iid shifts, using isomorphisms.
Pull a joining back through these maps. Apply the common-center
construction of Lemma~\ref{lem:convex} to all the iid coordinates
together, sampling a joint word at each center from the pulled-back
joining. Then apply the representing maps. Denote the resulting
joining by $T_L(\pi)$. Each marginal has the original law, and the
joint system is an essentially free iid factor, hence Bernoulli.

For any finite list of continuous tests, their integrals under
$T_L(\pi)$ approach those under $\pi$ uniformly over $\mathcal J$
as $L$ becomes left F{\o}lner. To see this, approximate the tests
uniformly by cylinders and each needed output symbol by a local
predictor on its own iid shift. The sum of the prediction errors
is independent of the joining since the marginals are fixed.
All predictor windows lie in a single cell with probability tending
to one. On that event their input law is exactly the desired one.
For fixed $L$ the new integrals depend continuously on the weights
of any finite mixture of joinings. Indeed the predictor version
involves finitely many independent samples from a law affine in
the weights, and the original integrals are uniform limits of
these continuous functions.

Fix $\pi_0$ in the fiber and choose a neighborhood given by strict
bounds on finitely many test integrals around their values at $\pi_0$.
Take a simplex in $P(\mathcal J)$ containing $z$ in its relative
interior and spanning the affine hull. Mix lifts of its vertices
with a common sufficiently large weight of $\pi_0$ to meet half
the neighborhood tolerances. Barycentric interpolation over the
smaller simplex gives joinings $\pi_v$ with $P(\pi_v)=v$. On a
closed relative ball about $z$ inside the simplex, the continuous map
\[
 v\longmapsto z+v-P(T_L(\pi_v))
\]
takes the ball into itself for sufficiently invariant $L$, by uniform
approximation. The new joinings remain in the given neighborhood.
At a fixed point the required equalities hold. In dimension zero
they hold automatically.
\end{proof}

\end{document}